\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,textwidth=155mm,textheight=238mm,centering]{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A finite-jet algebraic iteration for the metric-inducing operator},pdfauthor={Xiyu Hu}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\allowdisplaybreaks[1]
\begin{document}
\title[A finite-jet iteration for the metric-inducing operator]{A finite-jet algebraic iteration for the metric-inducing operator}
\author{Xiyu Hu}
\date{December 2026}
\begin{abstract}
Let $X$ be a closed smooth $n$-manifold and let $s_n=n(n+1)/2$. We prove Gromov's Conjecture 42 for Euclidean targets and closed sources. For $q>s_n$ the linearization of $F\mapsto F^*\delta$ admits a differential right inverse on an open dense set of smooth maps $X\to\mathbb R^q$. The inverse depends smoothly on a finite jet of $F$. A first count leaves an exceptional set which a typical map may meet. We show how to use an equation of this set, including one known only up to a power, to recover a missing column of an adjoint tensor. Repeating the argument raises the codimension of the exceptional set in at most $n$ steps. We explain how the resulting family of inverses enters the Nash--Moser iteration and why the differential inversion breaks down at $q=s_n$.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{intro}

How many squares does it take to describe a length? At a fixed point of a Riemannian surface the answer is two. In a neighbourhood of that point the answer can change, even if one is prepared to make the neighbourhood arbitrarily small. The distinction between the two questions will be important throughout the paper.

In the fifth section of the \emph{Disquisitiones Arithmeticae}, Gauss \cite[Art.~153]{Ga01} writes a binary quadratic form as
\[
Q(u,v)=au^2+2buv+cv^2.
\]
One asks which integers occur when $u,v$ range over the integers. For instance, $u^2+v^2$ represents $5$ and fails to represent $3$, as reduction modulo $4$ shows. There is a useful way to read the same expression a second time. Allow the three coefficients to vary from point to point and take $(u,v)$ to be the velocity of a traveller. The value of the form is now the square of the traveller's speed.

This comparison is our way of approaching the problem. The historical record gives us a particularly concrete reason to look at the second expression. In his paper on curved surfaces, presented in 1827, Gauss \cite[Arts.~11--13, 28]{Ga28} discusses a triangle of his survey with vertices at the Hohehagen, the Brocken and the Inselberg. Its angles exceeded two right angles in sum by about $14.85$ seconds of arc. Which measurements on the surface tell us how to compare such a triangle with a plane triangle?

Write $Y=Y(x,y)$ for a parametrized piece of surface in $\mathbb R^3$. A traveller moving with velocity $(u,v)$ has squared speed
\[
|uY_x+vY_y|^2=Eu^2+2Buv+Gv^2,
\]
where $E=|Y_x|^2$, $B=\langle Y_x,Y_y\rangle$ and $G=|Y_y|^2$. Gauss showed that one could recover the Gaussian curvature from the three functions $E,B,G$ and their derivatives through order two. Thus one can detect an obstruction to drawing an undistorted map of a small piece of the earth using measurements made entirely on the piece. One can roll a sheet into a cylinder, as the parametrization $(x,y)\mapsto(\cos x,\sin x,y)$ shows. One cannot roll it onto even a small open subset of the round sphere while preserving lengths.

There is also a direct historical connection with arithmetic. In his 1831 account of the second memoir on biquadratic residues, Gauss \cite[p.~177]{Ga31} considers objects arranged in rows of rows. To describe a displacement between them one uses two pairs of opposite units, $1,-1$ and $i,-i$. He asks at the end what becomes of this arithmetic question for more than two dimensions.

In the opening discussion of multiply extended magnitudes in his 1854 lecture, Riemann \cite[pp.~134, 138--141]{Ri68} mentions Gauss's work on biquadratic residues. When he turns to the measurement of lengths he refers specifically to Gauss's work on curved surfaces. The first reference concerns how many independent choices specify a point. The second concerns how to compare lengths once the points are specified. The link with the representation of integers suggested above is our interpretation. We know of no evidence that a difficulty with binary quadratic forms prompted Gauss's work on surfaces.

Riemann's next step is particularly helpful here. Suppose we know how to measure the speed of every curve before we have been told where the space lies. In modern notation we are given
\[
g_x(v,v)=\sum_{i,j=1}^n g_{ij}(x)v^iv^j,\qquad \operatorname{length}_g(\gamma)=\int\sqrt{g_{\gamma(t)}(\dot\gamma(t),\dot\gamma(t))}\,dt.
\]
Could this rule for measuring lengths be obtained by a change of coordinates from the usual one? Riemann counts $n$ functions in the coordinate change and
\[
s_n=\binom{n+1}{2}
\]
arbitrary functions in the metric. His count suggests why in general a change of coordinates will not suffice. It also suggests a way of changing the question. If we are short of functions, why require that the new functions be coordinates on the original space? Allow $q$ functions $F^1,\ldots,F^q$ and ask for
\begin{equation}\label{squares}
g=\sum_{\alpha=1}^q dF^\alpha\otimes dF^\alpha.
\end{equation}
Schl\"afli \cite[p.~13]{Sc72}, in a note on Beltrami's work dated 1871, considered the local problem of writing the line element in this form and singled out the count $q=s_n$. The local analytic theorem at this dimension is associated with Janet, Cartan and Burstin \cite{Ja26,Ca27,Gr17}.

\medskip\noindent\textbf{The number of functions.}\enspace
It is useful to regard $q$ as a measure of the complexity of a representation. There are several different quantities which one might count. For a smooth embedding it suffices that the functions distinguish points and that their differentials distinguish tangent vectors. On a compact manifold, take finitely many coordinate charts $(U_i,x_i)$ and a subordinate partition of unity $(\rho_i)$. Extend each block $(\rho_i,\rho_i x_i)$ by zero. Wherever $\rho_i>0$ one recovers $x_i$ by division. These blocks give an embedding, but their number depends on our choice of cover. Whitney's theorem \cite{Wh44} gives the uniform bound $2n$ for a smooth embedding.

For \eqref{squares} there is an extra issue even before one tries to save coordinates. The formula
\[
d(\rho_i x_i^j)=\rho_i\,dx_i^j+x_i^j\,d\rho_i
\]
shows why assembling local coordinates in this way changes the lengths. Even an orthonormal coframe need not consist of exact forms. On the half-plane $y>0$, for instance, the metric $y^{-2}(dx^2+dy^2)$ is the sum of the squares of $dx/y$ and $dy/y$. The first form fails to be closed. Could another choice of two forms work? The metric has curvature $-1$, so the answer is no. A representation by two exact squares would give a local isometry to the plane.

Gromov \cite[\S2.1, Problem~13]{Gr17} puts this count next to Waring's problem. For a fixed integer $p\ge2$ one asks how many $p$th powers of nonnegative integers suffice to represent every positive integer. In Gromov's differential Waring problem one fixes a class of symmetric $p$-forms and a regularity for the summands. One asks for the least $q$ for which each member of the class can be written
\[
G=\sum_{\alpha=1}^q (dF^\alpha)^{\otimes p}.
\]
At one point this gives a polynomial Waring decomposition into powers of linear forms. On a neighbourhood the linear forms have to be the differentials of the same $q$ functions throughout. There are $\binom{n+p-1}{p}$ coefficient functions to prescribe. Taking $p=2$ and positive definite $G$ brings us back to \eqref{squares}. Positive definiteness forces $F$ to be an immersion. Injectivity is an additional global condition.

Gromov goes on to compare Nash's perturbation argument with the circle method in the arithmetic problem \cite[\S2.1, pp.~9--11 of the preprint]{Gr17}. He is careful about how far to take the comparison. In particular he leaves open what could play the role of Nash's direct geometric constructions in arithmetic. For our purposes the useful part of the comparison is a question one can ask of a representation already in hand. If the summands change from $u_\alpha$ to $u_\alpha+v_\alpha$, the first change in a sum of squares is $2\sum_\alpha u_\alpha v_\alpha$. For a metric, the corresponding terms in the first change are
\[
2\sum_{\alpha=1}^q dF^\alpha(\xi)\,dV^\alpha(\xi)
\]
for every tangent vector $\xi$. We have to choose the $V^\alpha$ simultaneously for all $\xi$ and at all points. How much freedom is left under this restriction?

\medskip\noindent\textbf{What can be changed in a given representation?}\enspace
Suppose that we have already spent $q$ squares to represent one metric. Keeping the number of squares fixed, can we now represent every sufficiently small change in that metric by a small change in the same functions? Write
\[
\mathcal D_q(F)=F^*\delta,\qquad L_F V=\left.\frac{d}{dt}\right|_{t=0}\mathcal D_q(F+tV),
\]
where $\delta$ denotes the Euclidean metric. The equation for the first change is
\begin{equation}\label{linear}
 (L_F V)_{ij}=\langle F_i,\partial_jV\rangle+\langle F_j,\partial_iV\rangle=h_{ij},\qquad F_i=\partial_iF.
\end{equation}
Already for a curve there is a difference between solving this equation and giving a differential formula for its solution. On a straight unit-speed segment it asks for $2V_1'=h$. On an open segment, a compactly supported $h$ of nonzero integral has no compactly supported solution. On the unit circle $F(t)=(\cos t,\sin t)$ the formula $V=hF/2$ works for every $h$. The term involving $h'$ vanishes because $\langle F,F'\rangle=0$.

Nash's argument \cite{Na56} generalizes the second calculation. Put $v_i=\langle F_i,V\rangle$. Then
\begin{equation}\label{interaction}
h_{ij}=\partial_i v_j+\partial_j v_i-2\langle F_{ij},V\rangle.
\end{equation}
Set all $v_i$ equal to zero. There remain $n+s_n$ scalar conditions on $V$, which one can solve pointwise provided the $F_i$ and the $F_{ij}$, $i\le j$, are independent. Such a map is called free. Nash used this step as part of his global construction, which for compact manifolds gave the dimension $3s_n+4n$. G\"unther's subsequent work \cite{Gu89,Gu91} gave the bound $s_n+\max(2n,n+5)$. These global bounds count all the coordinates used to construct an embedding. Only some of Nash's coordinates are used to correct the last error.

In 1985 Gromov \cite[p.~132]{Gr85} isolated the question of perturbing an immersion. He compared the metric map with a map from a space of dimension $q$ to one of dimension $s_n$. On the side $q>s_n$ he conjectured a generic submersion property with infinite-dimensional fibres. In his later survey \cite[\S3.6.2, Conjecture~42]{Gr17} he asks for a specific mechanism. Can one solve \eqref{linear} by a differential operator in $h$ whose coefficients are themselves smooth functions of finitely many derivatives of $F$, on an open dense set of maps? This formulation is particularly suited to iteration. After the first correction the immersion has changed.

D'Ambra and Loi \cite{DL07} proved openness for a nonempty family of full second-rank maps from $\mathbb R^2$ to $\mathbb R^4$. De Leo \cite{De10} extended this result to maps from $\mathbb R^n$ to $\mathbb R^{s_n+n-1}$. Following the method of underdetermined linear systems in \cite[\S2.3.8]{Gr86}, De Leo \cite{De19} subsequently obtained, in particular, openness on an open dense subset of the full second-rank locus when
\[
q\ge s_n+n-\sqrt{n/2}+\tfrac12.
\]
Here full second rank means that the first and second derivatives together have the largest possible rank at every point. Density relative to this locus leaves a further question. Take $q=s_n+1$ and write a graph over the first $n$ coordinates. There are $s_n-n+1$ Hessians, each with $s_n$ entries. The locus where these rows become dependent has codimension $s_n-(s_n-n+1)+1=n$. A transverse intersection can consist of isolated points. A single such point would prevent us from applying an argument that assumes full rank everywhere. We will allow these jets.

\medskip\noindent\textbf{Main result.}\enspace
Throughout, $X$ is a compact smooth manifold without boundary of dimension $n\ge1$. We use the $C^\infty$ topology. A differential right inverse has the local form
\begin{equation}\label{inverse}
R_Fh(x)=\sum_{|\alpha|\le d} C_\alpha(x,j_x^J F)\,\partial^\alpha h(x),\qquad L_FR_Fh=h.
\end{equation}
The integers $d,J$ are finite. There is no prescribed bound on the order of differentiation of $h$ in this definition.

\begin{theorem}[Generic differential inversion]\label{main}
Let $q>s_n$. There is an open dense subset $\mathcal U$ of $C^\infty(X,\mathbb R^q)$ consisting of immersions on which \eqref{inverse} holds with smooth coefficients. The family $(F,h)\mapsto R_Fh$ is locally smooth tame. For each $F_0\in\mathcal U$ there is a smooth tame local section $S$ of $\mathcal D_q$ through $F_0$. Thus, for $g$ sufficiently close to $g_0=F_0^*\delta$,
\[
S(g_0)=F_0,\qquad S(g)^*\delta=g.
\]
\end{theorem}

\begin{proposition}[The determined dimension]\label{border}
Let $q=s_n$. At a generic immersion $2$-jet there is no differential right inverse on a neighbourhood of the base point for a map having that jet.
\end{proposition}

Theorem~\ref{main} concerns the Euclidean target in Conjecture~42 for closed sources. The theorem makes no real analyticity assumption. It is important to distinguish the order of the quantifiers. The theorem starts with an immersion and varies its metric. For a prescribed metric one has to find a realization to begin with. For instance, the recent preprints of Yang and Wang \cite{YWloc,YWpar,WY28,YW5,YWcrit} address prescribed metrics. Their critical-dimension preprint \cite[Theorem~1.1]{YWcrit} reports global smooth embeddings in $\mathbb R^{s_n}$ for $n\ge 2^{256}$. It uses the mean of the quadratic change of metric produced by oscillations. Proposition~\ref{border} concerns the possibility of a differential formula for the linear correction. Its argument places no restriction on such a use of the quadratic term.

\medskip\noindent\textbf{Organization.}\enspace
Section~\ref{setup} gives the proof setup and an overview. We first leave the tangential term in \eqref{interaction} available and see what it can do for a surface in four-space. In Section~\ref{first} we obtain the first polynomial identity. Sections~\ref{extract} and~\ref{directions} determine what information can be obtained at its zeros and how often that information is insufficient. Section~\ref{iterate} proves the finite iteration. In Sections~\ref{global} and~\ref{smooth} we construct the right inverse and carry out the analytic correction. Section~\ref{limit} treats the determined dimension. The final section records how the problem and the proof arose.

\section{Proof setup and overview}\label{setup}

Before we turn to the proof, we explain why the number of functions matters twice. In \eqref{squares} the $q$ functions have to produce $s=s_n$ functions. Put $N_j=\binom{n+j}{n}$ for $j\ge0$, and $N_{-1}=0$. A Taylor polynomial of degree $j$ in $n$ variables has $N_j$ coefficients. The map from $(j+1)$-jets of $F$ to $j$-jets of the metric has at most $q(N_{j+1}-1)$ parameters, since translation does not affect the metric. The target has $sN_j$ parameters. For $q<s$ the first number is smaller for all sufficiently large $j$. The jet map is polynomial, so its image lies in a proper algebraic subset. The condition that the constant metric coefficient be positive definite is open and cannot remove this obstruction.

For $q=s+1$ this count leaves room. Nevertheless, the extra function does not give us even a pointwise formula when $n>1$. Indeed, suppose $R_Fh=A(x)h(x)$. Comparing the coefficients of the first derivatives of $h$ in the diagonal equations in \eqref{linear} gives $\langle F_i,AH\rangle=0$ for all $i$ and all symmetric matrices $H$. Hence $\operatorname{im} A$ lies in the normal space. In \eqref{interaction} we have $v=0$, so this normal space must map onto a space of dimension $s$. This requires $q-n\ge s$. We are short of $n-1$ directions at $q=s+1$.

Where can these directions come from? If we retain $v$, the first term in \eqref{interaction} can supply part of the required metric. But it also differentiates any expression we put in for $v$. This creates new terms which must cancel identically for arbitrary $h$. We start with an example in which one can see the cancellation.

\subsection{A fourth derivative on a surface in four-space}\label{model}

Take $\Omega=(-1,1)^2$ and consider
\begin{equation}\label{modelmap}
F_\lambda(x,y)=\left(x,y,xy,\frac{x^2+y^2}{2}+\frac{\lambda xy^3}{6}\right).
\end{equation}
At the origin all these maps have the same derivatives through order three. We claim that $L_{F_0}$ has no differential right inverse on $\Omega$, whereas for every $\lambda\ne0$ there is one of order at most two. We will also see the cost of this inverse as $\lambda$ tends to zero.

Write $F=(x,y,f^1,f^2)$ and $V=(b,w)$ with $b,w$ two-component columns. Use $v=b+(Df)^t w$ as in \eqref{interaction}. The two diagonal equations read
\[
\frac{h_{11}}2=\partial_xv_1-w_2,\qquad \frac{h_{22}}2=\partial_yv_2-a w_2,\qquad a=1+\lambda xy.
\]
Eliminating $w_2$ leaves just one equation
\begin{equation}\label{T}
T v:=\partial_yv_2-a\partial_xv_1=H,\qquad H=\tfrac12(h_{22}-a h_{11}).
\end{equation}
For $\lambda=0$, a solution is $v_1=0$, $v_2(x,y)=\int_0^y H(x,t)\,dt$. But take a nonnegative, compactly supported $H$ of integral one and set $h_{22}=2H$, $h_{11}=h_{12}=0$. A differential formula gives compactly supported $v$, and the integral of $Tv$ would be zero.

For $\lambda\ne0$ start with $v=(-xH,0)$. This gives $aH+axH_x$. There is a useful choice of two functions for which the derivatives of highest order cancel,
\begin{equation}\label{curl}
T(-U_y,-aU_x)=-a_y U_x=-\lambda x U_x.
\end{equation}
The unwanted derivative term was $axH_x$. Taking $U=aH$ in \eqref{curl} and adding $1/\lambda$ times this correction gives
\[
v_1=-xH-\lambda^{-1}(aH)_y,\qquad v_2=-\lambda^{-1}a(aH)_x.
\]
Indeed $Tv=aH+axH_x-x(aH)_x=(a-xa_x)H=H$. We can now recover the other components in the order
\[
\begin{aligned} w_2&=\partial_xv_1-h_{11}/2,\\ w_1&=(\partial_yv_1+\partial_xv_2-\lambda y^2 w_2-h_{12})/2,\\ b&=v-(Df)^tw . \end{aligned}
\]
This proves the claim. Each equation has been used once. In particular the mixed equation is still available after the first two equations have been solved.

The factor $1/|\lambda|$ has a meaning. For the same fixed test function $H$ as above, integration by parts gives
\[
1=\int_\Omega Tv=\lambda\int_\Omega yv_1,\qquad 1\le 2|\lambda|\,\|v_1\|_\infty.
\]
Since $DF_\lambda$ stays bounded for $|\lambda|\le1$, every differential right inverse has $C^2\to C^0$ norm at least $c/|\lambda|$ when this norm is finite. The displayed formula has norm at most $C/|\lambda|$. Even within this very simple family, the part of the jet that enables a correction also controls the price of using it.

\subsection{Reading the same calculation backwards}\label{dualmodel}

There is a way to find the cancellation in \eqref{curl} without guessing $v$. Suppose that $Tv=H$ admits a differential solution $v=BH$. Then $B^*T^*u=u$. We should therefore try to recover a scalar $u$ from
\[
U=\partial_x(au),\qquad W=-\partial_yu.
\]
The mixed derivative of $u$ disappears from $U_y+\partial_x(aW)=\partial_x(a_yu)$. To remove $u_x$ as well, subtract a multiple of the original equation,
\begin{equation}\label{exampleminor}
a\{U_y+\partial_x(aW)\}-a_yU=(a a_{xy}-a_xa_y)u.
\end{equation}
The coefficient on the right is $\lambda$ for \eqref{modelmap}. Taking the adjoint of this identity gives a right inverse when $\lambda\ne0$.

Now replace $a$ by $1+x\psi(y)$, which is obtained by replacing $\lambda xy^3/6$ by $x\Phi(y)$ with $\Phi''=\psi$. The right side of \eqref{exampleminor} is $\psi'(y)u$. Suppose $\psi'(y)=y^k$ with $k\ge1$. Dividing by $y^k$ would lose the line $y=0$. Instead, for every $j\ge1$ we have
\begin{equation}\label{peelmodel}
\partial_y(y^ju)+y^jW=j y^{j-1}u.
\end{equation}
Starting with $y^ku$, one recovers $u$ in $k$ more operations, including on that line. The zero set of $y^k$ is the same for all $k$, although the number of differentiations in this calculation depends on $k$. We shall keep track of precisely this distinction.

\subsection{The adjoint equations}\label{stress}

Let $m=q-n$. Choose $n$ ambient coordinates whose differentials are independent. With these as source coordinates and with an ambient permutation we can write $F=(x,f)$, where $f=(f^1,\ldots,f^m)$. We express the linearization at a fixed map in this chart. We do not constrain the variation to fix the first $n$ coordinates. Indeed, setting $V=(b,w)$, the change of variables
\begin{equation}\label{change}
A_F V=(v,w),\qquad v=b+(Df)^tw
\end{equation}
is invertible, and \eqref{interaction} gives $L_F=\widetilde L_f A_F$ with
\begin{equation}\label{graph}
(\widetilde L_f(v,w))_{ij}=\partial_i v_j+\partial_j v_i-2\sum_{\alpha=1}^m f^\alpha_{ij}w_\alpha.
\end{equation}
Pair this equation with a symmetric contravariant tensor density $\sigma$. We suppress the coordinate density and sum over all ordered pairs $i,j$, so that the off-diagonal entries count twice. Integration by parts gives $\widetilde L_f^*=-2P_f$, where
\begin{equation}\label{adjoint}
P_f\sigma=(\operatorname{div}\sigma,H\sigma),\qquad \begin{aligned} (\operatorname{div}\sigma)^j&=\sum_i\partial_i\sigma^{ij},\\ (H\sigma)_\alpha&=\sum_{i,j}f^\alpha_{ij}\sigma^{ij}. \end{aligned}
\end{equation}
We call $\sigma$ a stress. A left inverse $BP_f=I$ yields the right inverse $-\tfrac12 A_F^{-1}B^*$ of $L_F$. The converse follows by taking adjoints as well. Notice how the two terms of \eqref{graph} now interact. The Hessians measure $m$ linear combinations of the entries of the stress with no differentiation. The divergence equations allow a measurement to be differentiated without introducing all the first derivatives of the stress.

\subsection{What one step has to accomplish}\label{overview}

The general replacement for $\psi'u$ is $a\sigma$, where $a$ is a polynomial in derivatives of $f$. Our aim is to have a list of such measurements, each obtained by differentiating the given data $P_f\sigma$. At a point one nonzero coefficient suffices. Therefore the obstruction left by a list is its common zero set.

Here is the difficulty with using \eqref{peelmodel} in several variables. From $a\sigma$ and $\operatorname{div}\sigma$ we get
\[
\operatorname{div}(a\sigma)-a\operatorname{div}\sigma=\sigma\,Da.
\]
If $Da=e^1$, we have read the first column of $\sigma$. It may agree with information already present in $H\sigma$. At $q=s+1$ the kernel of a general $H$ has dimension $n-1$, and the new column has $n$ entries. We need to use the column in a direction which separates all the stresses left in this kernel. We also need the direction to come from the derivative of an equation of the exceptional set. Either requirement by itself would be easier.

We resolve these requirements in the following order. First choose a component on which all measurements vanish. Take a covector normal to that component in the space of jets. It has a highest nonzero order, say $d$. The derivatives of $f$ of order $d+1$ can be varied in the component, or in its lift, while the second derivatives stay fixed. This gives freedom to prescribe the direction in the source in which we read the column. Only after making this choice do we choose a polynomial giving the prescribed normal. Its power is available as a measurement. Section~\ref{extract} explains why this is enough.

There are two different iterations in the proof. In the first one the point of the jet space is allowed to vary in order to prove a polynomial identity. We retain every previous identity. In the second one an actual immersion changes, and the error is recomputed at the new immersion. The output of the first iteration has to be a formula valid on a neighbourhood in order for the second iteration to start.

\section{Obtaining the first polynomial identity}\label{first}

For the algebraic part of the argument we work over $\mathbb C$. All jet coordinates below are ordinary derivatives without factorials. Let
\[
\mathcal A_\ell=\mathbb C[z^\alpha_\beta:1\le\alpha\le m,\ 2\le|\beta|\le\ell],\qquad \mathcal A=\bigcup_{\ell\ge2}\mathcal A_\ell.
\]
The coordinate $z^\alpha_\beta$ represents $\partial^\beta f^\alpha$ and $D_i z^\alpha_\beta=z^\alpha_{\beta+e_i}$. Extend $D_i$ by the product rule. Write $\mathcal J_\ell$ for the affine space with coordinate ring $\mathcal A_\ell$. Both the value and the first derivatives of $f$ have disappeared from \eqref{adjoint}. We will use this fact in Section~\ref{iterate}.

\begin{definition}[Recoverable multipliers]\label{recover}
We call $a\in\mathcal A$ recoverable if for some finite matrix differential operator $B$ with coefficients in $\mathcal A$ there is an identity
\begin{equation}\label{identity}
a\sigma=B(P_f\sigma)
\end{equation}
in the independent jet coordinates of $f$ and $\sigma$. On substituting any smooth $f$ this is an identity of fields on the coordinate chart.
\end{definition}

Multiplication on the output of $B$ and addition of operators show that the recoverable multipliers form an ideal. When we work in $\mathcal A_\ell$ we require only that the multiplier belong to that ring. The formula for $B$ may use higher jets. In particular differentiating \eqref{identity} later is legitimate. A formula valid only at an individual jet would not have this property.

\begin{proposition}[Initial multiplier]\label{firstprop}
Put
\begin{equation}\label{rchoice}
r=\max\left\{0,\left\lceil\frac{n^2}{q-s}\right\rceil-n\right\}.
\end{equation}
There is a nonzero recoverable polynomial $\Delta\in\mathcal A_{r+2}$. The operator recovering $\Delta\sigma$ uses at most $r$ derivatives of the data.
\end{proposition}

\begin{proof}
We first explain what the rank test should measure. At a point, say the origin, consider the matrices
\begin{equation}\label{Mtest}
\begin{aligned} M(z):j^r_0\sigma&\longmapsto \big(j^{r-1}_0\operatorname{div}\sigma,\ j^r_0(H\sigma)\big),\\ E:j^r_0\sigma&\longmapsto\sigma(0). \end{aligned}
\end{equation}
The first block is omitted for $r=0$. If the entire $r$-jet were recoverable, $M$ would have zero kernel. We need only the value of the stress. Thus the exact question is whether $\ker M(z)\subset\ker E$. This saves us from having to rule out stresses whose first nonzero term comes late in the jet.

The divergence map onto $n$ scalar $(r-1)$-jets is surjective. For a prescribed $j$th output, integrate its Taylor polynomial in $x_j$ and put the result in the $jj$ entry, taking all off-diagonal entries zero. Hence the space of divergence-free $r$-jets has dimension
\begin{equation}\label{stresscount}
sN_r-nN_{r-1}.
\end{equation}
In its projectivization restrict to stresses with $\sigma(0)\ne0$. Projectivizing the whole jet removes one parameter. Denote the resulting locally closed set by $\mathcal P$.

Fix a point of $\mathcal P$ and a representative stress. What is the cost to $f$ of being annihilated by this stress? For every multi-index $\beta$ of length $i\le r$, the equation in the $\alpha$th component is
\begin{equation}\label{triangular}
\partial^\beta(H\sigma)_\alpha(0) =\sum_{j,k}\sigma^{jk}(0)z^\alpha_{\beta+e_j+e_k}+E_{\alpha,\beta},
\end{equation}
where $E_{\alpha,\beta}$ uses derivatives of $f$ of order at most $i+1$. The new linear map for each $\alpha$ contracts a symmetric $(i+2)$-tensor with $\sigma(0)$. Its transpose, under the symmetric tensor pairing, is multiplication by the nonzero polynomial $\sum_{j,k}\sigma^{jk}(0)t_jt_k$ on forms of degree $i$. Multiplication is injective, including when the quadratic form is singular. This is why the condition on the value of the stress is exactly the one we imposed.

Starting with $i=0$, the equations at each order thus impose their full number of independent conditions on the new derivatives, whatever choices were made at the preceding orders. They impose $mN_r$ conditions in total. If $\mathcal I$ is the incidence in $\mathcal J_{r+2}\times\mathcal P$ given by $j^r_0(H\sigma)=0$, this proves
\[
\dim\mathcal I\le\dim\mathcal J_{r+2}+sN_r-nN_{r-1}-1-mN_r.
\]
Now $N_{r-1}/N_r=r/(n+r)$, including $r=0$. Consequently
\begin{equation}\label{balance}
mN_r-(sN_r-nN_{r-1})=N_r\left(q-s-\frac{n^2}{n+r}\right)\ge0.
\end{equation}
In the borderline case of equality it is the one parameter saved by projectivization that makes the incidence too small. Its projection has proper Zariski closure. Off that closure every row of $E$ is in the row space of $M$.

Choose row and column indices $I,J$ of a nonzero minor $\Delta=\det M_{I,J}$ of the generic rank. On the dense open set where this minor is nonzero and the row-space conclusion holds, restriction to the columns $J$ determines the coefficients in the selected rows. Thus
\begin{equation}\label{cramer}
\Delta E=E_{*,J}\operatorname{adj}(M_{I,J})M_{I,*}.
\end{equation}
Both sides are polynomial matrices, so they agree on the entire jet space. Applying this identity to $j^r_0\sigma$ and varying the base point proves the proposition.
\end{proof}

For $n=2$ and $q=4$ one has $r=2$, $N_2=6$ and $N_1=3$. The stress jet has $18$ coefficients, the divergence gives $6$ conditions and projectivization leaves $11$ parameters. There are $12$ equations on $f$. Thus the fourth derivatives of the surface in Section~\ref{model} occur at precisely the first order at which this count works.

It would be tempting to increase $r$ in \eqref{balance} until the excess is much larger than $n$. This would exclude many more jets supporting a stress with nonzero value. The row coefficients in \eqref{cramer} would still have to be chosen across changes of rank. Even a matrix with a solution at every parameter need not admit continuous choices. For example the row $(1,0)$ lies in the row span of
\[
\begin{pmatrix}1&t\\0&t^2\end{pmatrix}
\]
for all $t$, but for $t\ne0$ the second coefficient of the combination is $-1/t$. The rest of the algebraic argument concerns the zeros of denominators in identities that are already valid everywhere.

\section{Differentiating a measurement at its zeros}\label{extract}

Write $U=\mathbb C^n$, identify a stress at a point with a matrix in $\operatorname{Sym}^2 U$, and regard $H$ as a linear map to $\mathbb C^m$. For $\xi\in U^*$ define
\begin{equation}\label{stack}
T_\xi S=(HS,S\xi).
\end{equation}
We will say that $\xi$ is good for $H$ if $T_\xi$ is injective. This is the condition that one $s$ by $s$ submatrix of the stack have nonzero determinant.

Suppose first that $a$ itself is recoverable. By the product rule
\begin{equation}\label{bracket}
\operatorname{div}(a\sigma)-a\operatorname{div}\sigma=\sigma Da,\qquad Da=(D_1a,\ldots,D_na).
\end{equation}
Together with the data $H\sigma$, this gives $T_{Da}\sigma$. Multiplication by an adjugate recovers $b\sigma$ for any maximal minor $b$ of this matrix. If $a$ vanishes at a point but $Da$ is good there, we have recovered the entire stress near the point.

This observation alone does not give an iteration. For example if the measurement is $a^2\sigma$, then $D(a^2)$ is zero everywhere on $a=0$. We need the direction $Da$ even though the only known identity has coefficient $a^2$. The following calculation allows us to work with the equations of the reduced zero set.

\begin{lemma}[Extraction from a power]\label{extraction}
If $a^k$ is recoverable for an integer $k\ge1$ and $b$ is any maximal minor of $T_{Da}$, then $b^{2k}$ is recoverable.
\end{lemma}

\begin{proof}
Suppose that $g=a^j b^u$ is recoverable, with $j>0$ and $u\ge0$. The first differentiation produces two terms, one of which contains $Db$. We can pay a factor of $b$ to make the coefficient of that term equal to a known multiplier. In fact
\begin{equation}\label{cancel}
b\{\operatorname{div}(g\sigma)-g\operatorname{div}\sigma\} -u(g\sigma)Db=j a^{j-1}b^{u+1}\sigma Da.
\end{equation}
The left side can be computed by differentiating the known expression for $g\sigma$ and using the data. The term involving $Db$ needs no division, including when $u=0$. Divide by $j$ and supply $a^{j-1}b^{u+1} H\sigma$ from the original data. The resulting vector is
\[
a^{j-1}b^{u+1}T_{Da}\sigma.
\]
Select the rows defining $b$ and multiply by their adjugate. This pays one further factor of $b$ and gives $a^{j-1}b^{u+2}\sigma$. Iterating the implication
\begin{equation}\label{step}
(j,u)\longmapsto(j-1,u+2)
\end{equation}
from $(k,0)$ ends at $(0,2k)$. The only divisions in these identities are by nonzero integers.
\end{proof}

For instance, if only $a^2\sigma$ is known, the intermediate measurement is $ab^2\sigma$. Its derivative still contains $Db$, which is the reason for the subtraction in \eqref{cancel}. The next measurement is $b^4\sigma$. At this point it is harmless that the fourth power may vanish to high order somewhere else. The lemma can be applied anew to an equation of the next reduced exceptional set.

There are two orders to keep separate. If $a\in\mathcal A_\ell$, then $b\in\mathcal A_{\ell+1}$ and taking powers does not change this. In contrast, each use of \eqref{cancel} differentiates the recovery formula once, and the coefficients may involve $Db$. Thus a single new jet level for the exceptional set can cost many derivatives in the formula for the inverse.

\section{When does every direction fail?}\label{directions}

For a fixed $\xi\ne0$, there is a simple test for whether this direction is bad. After a change of basis take $\xi=e^n$. A symmetric matrix satisfying $S\xi=0$ has its last row and column zero. The restriction of $H$ to the remaining symmetric block is an $m$ by $(s-n)$ matrix. At $q=s+1$ it has one more row than columns. Its rank can drop on a set of codimension two when $n\ge2$. For transversality on a surface even this is one dimension short.

This computation also tells us what to estimate. We are allowed to choose the last column after seeing $H$. Thus we should count the $H$ for which every choice fails. The kernels of singular symmetric matrices then have to cover an entire projective space.

\begin{lemma}[Exceptional Hessians]\label{bad}
Suppose $m\ge s-n+1$. In $\operatorname{Hom}(\operatorname{Sym}^2 U,\mathbb C^m)$ the set $\mathcal B$ of maps $H$ with no good nonzero covector is algebraic and has codimension at least $2n$.
\end{lemma}

\begin{proof}
All maximal minors of $T_\xi$ are polynomials in $\xi$ with coefficients polynomial in $H$. Their simultaneous identical vanishing in $\xi$ defines $\mathcal B$. For $n=1$ the map $S\mapsto S\xi$ is already injective for $\xi\ne0$, so assume $n\ge2$.

For $H\in\mathcal B$ write $\Sigma_j(H)$ for the projective rank-$j$ stratum in $\mathbb P(\ker H)$. Each $[S]\in\Sigma_j(H)$ accounts for a projective space of covectors of dimension $n-j-1$. Since the union of these spaces must cover $\mathbb P(U^*)$, for some $1\le j<n$ we have
\begin{equation}\label{cover}
\dim\Sigma_j(H)\ge j.
\end{equation}
Indeed, otherwise all the incidences $([S],[\xi])$ with $S\xi=0$ would have dimension at most $n-2$, and there are only finitely many ranks.

The affine rank-$j$ stratum in $\operatorname{Sym}^2 U$ has dimension
\[
d_j=j(n-j)+\frac{j(j+1)}2=s-\binom{n-j+1}{2}.
\]
One first chooses the image $j$-plane and then a nondegenerate symmetric tensor on it. Put $D=ms$. Consider the incidence of $H$ with an ordered tuple of $j+1$ independent projective rank-$j$ points annihilated by $H$. Its dimension is at most
\[
D+(j+1)(d_j-1)-m(j+1),
\]
since for any such tuple the vanishing conditions on each row of $H$ are independent.

We need the dimension of the image in the $H$ variable. This is where the use of an entire family in \eqref{cover} matters. A component of $\Sigma_j(H)$ of dimension at least $j$ spans a projective space of dimension at least $j$. Choose the points successively outside the span of the preceding ones. Independence is a nonempty Zariski-open condition on the product of $j+1$ copies of the component. Hence the fibre over every $H$ satisfying \eqref{cover} has dimension at least $j(j+1)$. The fibre dimension inequality gives a codimension of at least
\begin{equation}\label{badbound}
(j+1)(m-d_j+1+j)\ \ge\ (j+1)\left(2+\binom{n-j}{2}\right)\ \ge\ 2n.
\end{equation}
For the last inequality put $t=n-j$. It is an equality at $t=1$, and for $t>1$ it reduces to $(j+1)t\ge4$. Taking the finite union over $j$ proves the result.
\end{proof}

In the surface example $H$ is a two by three matrix. If it has rank two, a single nonzero stress spans its kernel and almost any column direction detects that stress. The lemma also allows rank drops. For use in the next section, the important fact is that the entries of $H$ are independent second derivative coordinates, up to fixed factors of two on mixed entries. Consequently $\mathcal B$ has the same codimension when pulled back to any $\mathcal J_\ell$, $\ell\ge2$.

\section{The iteration on the exceptional set}\label{iterate}

Let $c_1,\ldots,c_h\in\mathcal A_\ell$ be a finite list of recoverable multipliers, at least one of which is nonzero. Define
\[
I=(c_1,\ldots,c_h)\subset\mathcal A_\ell,\qquad Z=V(I)\subset\mathcal J_\ell.
\]
Write $\pi:\mathcal J_{\ell+1}\to\mathcal J_\ell$ for the projection. The set $Z$ records the failure of the formulas on the list. Its points need not be genuine obstructions to every possible inverse. This distinction is the reason we can hope to make $Z$ smaller by working on it.

What should one look for on an irreducible component $S$ of $Z$? It suffices to find one point of $\pi^{-1}S$ at which a new identity has nonzero multiplier. No lower bound along the whole component is required. Indeed, a polynomial which is nonzero at one such point cuts the lifted component in a proper closed subset. This is the gain which will be repeated.

\subsection{Two different derivatives}\label{conormal}

A polynomial $a$ on $\mathcal J_\ell$ has an ordinary differential $da$ in the jet variables. Its total derivative $Da$ takes values in $U^*$ and is evaluated one level higher. More explicitly, for $z'\in\mathcal J_{\ell+1}$, $z=\pi z'$ and a jet covector $\eta$ at $z$, set
\begin{equation}\label{transport}
\mathcal T_{z'}(\eta)_i =\sum_{\alpha,\beta}\eta^\alpha_\beta\,z'^\alpha_{\beta+e_i}, \qquad Da(z')=\mathcal T_{z'}(da(z)).
\end{equation}
The indices in the sum satisfy $2\le|\beta|\le\ell$. The covector $da$ will come from geometry in the jet space. The covector $Da$ must separate stresses in the source. The following lemma relates the two choices.

\begin{lemma}[One component]\label{cut}
Let $S$ be an irreducible component of $Z$ of codimension at most $n$. There are $a\in\sqrt I$, an integer $k\ge1$ and a maximal minor $b$ of $T_{Da}$ such that $a^k\in I$ and $b$ does not vanish identically on $\pi^{-1}S$. Consequently $b^{2k}\in\mathcal A_{\ell+1}$ is a recoverable multiplier which cuts $\pi^{-1}S$ properly.
\end{lemma}

\begin{proof}
Work on the smooth part of $S$ away from the other components of $Z$. At such a point the differentials of generators of $\sqrt I$ span the conormal space of $S$. Indeed the reduced union coincides there locally with $S$, and the differentials of generators of its vanishing ideal cut out the Zariski tangent space. The use of the radical is essential even for a smooth hypersurface given by a repeated equation.

\medskip\noindent\textbf{Which derivatives may be changed?}\enspace
Decompose the ambient cotangent space into blocks according to the order of the derivative coordinates. Let $d$ be the largest order at which the projection of the conormal space to that block is nonzero at a general smooth point of $S$. This is well defined. On the smooth locus we are asking for the generic ranks of finitely many maps of vector bundles. Since the component is proper and the first block is the Hessian block, $2\le d\le\ell$.

We claim that $S$ is a product with the entire space of variables of orders higher than $d$. To see this, take any constant vector $e$ in those coordinates and any polynomial $p$ vanishing on $S$. The vector $e$ annihilates every conormal covector on a dense smooth subset. Hence $\partial_e p$ vanishes there, and so on all of $S$. The same is true of every successive derivative. For $z\in S$ the finite Taylor expansion
\[
p(z+te)=\sum_{j\ge0}\frac{t^j}{j!}\partial_e^j p(z)
\]
therefore vanishes identically. Applying this to every $p$ in the prime ideal of $S$ proves the claim. Translations in these directions also preserve the conormal spaces under the usual identification of the ambient cotangent spaces.

\medskip\noindent\textbf{Prescribing a direction.}\enspace
Lemma~\ref{bad} allows us to choose a smooth point $z_0$ as above at which $H$ has a good direction, since $2n>n$. Fix a conormal $\eta$ at $z_0$ having nonzero component of order $d$. Choose a lift of $z_0$ and vary its coordinates of order $d+1$. If $d=\ell$ these are just the new coordinates. If $d<\ell$ the projected point moves in $S$ by the product property, and the same $\eta$ stays conormal. We restrict to the nonempty open set where the projection avoids the other components.

Throughout this variation $H$ is unchanged, since $d+1\ge3$. By \eqref{transport}, $\mathcal T_{z'}(\eta)$ varies affinely. Choose $\alpha$ with
\[
Q(t)=\sum_{|\beta|=d}\eta^\alpha_\beta t^\beta\ne0.
\]
The transpose of the linear part, projected to this $\alpha$ block, sends $(u_i)$ to the coefficients of $Q(t)\sum_i u_i t_i$. It is injective. Thus the affine map onto $U^*$ is surjective. The inverse image of the good directions is a nonempty Zariski-open set in the free coordinates. It meets the open set just specified, so choose $z'$ in their intersection.

\medskip\noindent\textbf{Choosing the equation last.}\enspace
At $z=\pi z'$ we now choose a constant linear combination $a$ of the generators of $\sqrt I$ whose differential is $\eta$ there. We only prescribe this differential at $z$. If we had fixed $a$ before moving the point, its differential could have changed with the free variables. The order of the choices is what makes the preceding surjectivity applicable.

By construction $Da(z')$ is good. Take a maximal minor $b$ nonzero there. Since $a\in\sqrt I$, some power $a^k$ is a polynomial combination of the original list and is therefore recoverable. Lemma~\ref{extraction} recovers $b^{2k}$. Its value at $z'$ is nonzero, as required.
\end{proof}

\medskip\noindent\textbf{A rank drop on a surface.}\enspace
Here is a local calculation illustrating the choice in Lemma~\ref{cut}. Take $n=2$, $q=4$ and consider the codimension-two locus where the two Hessian rows are dependent. Suppose for this calculation that this locus is the remaining exceptional set. Take a rank-one point with
\[
D^2f^1=\begin{pmatrix}0&0\\0&1\end{pmatrix},\qquad D^2f^2=0.
\]
We know only $\sigma^{22}$ from the Hessian equations. Reading the second column gives $\sigma^{12}$ as well, but still misses $\sigma^{11}$. Reading the first column gives both missing entries. Can the first column actually arise from an equation of the rank drop?

Consider the minor
\[
a=f^1_{yy}f^2_{xx}-f^1_{xx}f^2_{yy}.
\]
At our point $Da=(f^2_{xxx},f^2_{xxy})$. The cubic terms of $f^2$ have no effect on either Hessian here. Taking $f^2=x^3/6$ to third order gives exactly the column we wanted. The three rows consisting of the first Hessian and the two entries of $\sigma Da$ read $(\sigma^{22},\sigma^{11},\sigma^{12})$. The corresponding minor $b$ is a unit at the point. Choosing $f^2=x^2y/2$ would have given the second column and left the first entry undetermined.

The calculation is conditional on the choice of the remaining set. A minor of $H$ need not be a recoverable multiplier. What justified using $a$ in this example is that it vanishes on the stipulated set, so a power belongs to the current ideal by the Nullstellensatz. In the proof for an arbitrary list this is the role of taking the conormal from the radical of the whole ideal.

\subsection{Completing a round}\label{round}

\begin{proposition}[Finite iteration]\label{raises}
Set $\ell_i=r+2+i$, with $r$ as in \eqref{rchoice}. There are finite lists of recoverable multipliers on $\mathcal J_{\ell_i}$, for $0\le i\le n$, with common zero sets $Z_i$ satisfying
\begin{equation}\label{codim}
Z_{i+1}\subset\pi_i^{-1}Z_i,\qquad \operatorname{codim}_{\mathcal J_{\ell_i}}Z_i\ge i+1.
\end{equation}
Here $\pi_i$ projects from level $\ell_{i+1}$ to level $\ell_i$, and the empty set has infinite codimension.
\end{proposition}

\begin{proof}
Begin with $\Delta$ from Proposition~\ref{firstprop}. At the next level keep the old list by pullback. For each component of $Z_i$ of codimension at most $n$, adjoin the multiplier supplied by Lemma~\ref{cut}. There are finitely many such components. Each lifted component is irreducible of the old codimension, since the lift is a product with an affine space. Each of the indicated components is cut properly, and the components already of codimension greater than $n$ need no attention. Every component of the new zero set is contained in one of the old lifts. It follows that the new lower bound is at least $\min(i+2,n+1)$. This proves \eqref{codim} by induction.
\end{proof}

For a surface in four-space the first equations use fourth derivatives. A hypersurface left at that stage can meet the source in a curve. After one round only sets of codimension at least two remain, and isolated intersections still matter. A second round puts the codimension above two. In general the sufficient test uses
\begin{equation}\label{level}
L=r+2+n,\qquad L=n^2+2\quad\text{when }q=s+1.
\end{equation}
This is an order for recognizing the open set. In \eqref{step} the number of differentiations needed to produce a new identity depends on the exponent $k$. We do not claim that either $d$ or $J$ in \eqref{inverse} is bounded by $L$.

\section{A differential formula on an open set of maps}\label{global}

We have constructed finitely many identities $c_\nu\sigma=B_\nu P_f\sigma$. We now pass from a statement about polynomials at one point to a statement about one operator acting on an entire manifold. There are two issues. A typical map must be able to use at least one identity at every point, and the choice of formulas has to remain smooth when the map moves.

\subsection{Avoiding the common zeros}\label{avoid}

Let $L$ be as in \eqref{level}. On the real graph jets put
\begin{equation}\label{weight}
D(z)=\sum_\nu |c_\nu(z)|^2.
\end{equation}
Where $D>0$ the single operator
\begin{equation}\label{average}
B_f=D^{-1}\sum_\nu \overline{c_\nu}\,B_\nu
\end{equation}
satisfies $B_fP_f=I$. All multiplications here are on the output. Taking the real part of the coefficients gives a real left inverse. In particular, we do not need to choose the largest minor at each point, a choice which could jump as the map varies.

The real zeros of $D$ lie in a finite union of smooth real strata of codimension at least $n+1$. Here is the dimension argument. Intersect the complex zero set in Proposition~\ref{raises} with its conjugate, without changing its real points. The result is defined over $\mathbb R$ and still has complex codimension at least $n+1$. On the smooth part of a component invariant under conjugation, at a real point the real tangent dimension equals the complex dimension. Intersections of different components and the singular loci have smaller dimension. A real point on a component which is not invariant belongs also to its conjugate. Removing these lower dimensional sets and repeating proves the asserted covering by smooth pieces. A covering by smooth pieces suffices for the transversality argument.

On the immersion part of the jet bundle choose a projection to $n$ of the ambient coordinates and write a map as $(u,w)$, where $du$ is invertible. The graph function is $f=w\circ u^{-1}$. At fixed jet of $u$, passage from the jet of $w$ to the jet of $f$ is invertible, with inverse given by composition with $u$. In particular projection to the derivatives of $f$ of orders $2,\ldots,L$ is a submersion. Pullback preserves the codimension estimate. This observation also explains why using graph coordinates for each new immersion is legitimate. Differentiation in those coordinates is expressed using the inverse matrix of $du$ and source derivatives.

Let $\mathcal O$ be the open subset of the real $L$-jet bundle where at least one such projection works and $D>0$ in its graph chart. A jet outside $\mathcal O$ is either singular to first order or belongs to the exceptional strata in an available chart. The rank strata for failure of immersion have codimension at least $q-n+1>n$. Using a countable atlas, the complement of $\mathcal O$ is thus covered by countably many submanifolds of codimension greater than $n$. Jet transversality \cite[Chapter~3]{Hi76} makes the set
\begin{equation}\label{goodset}
\mathcal U=\{F\in C^\infty(X,\mathbb R^q):j^L F(X)\subset\mathcal O\}
\end{equation}
dense. It is open by compactness of $X$.

\subsection{The order of localization and adjunction}\label{glue}

Restore the density pairing and the change of variables \eqref{change}. In the local coordinates $L_F^*=-2 A_F^*P_f$, so
\[
B'_F=-\tfrac12 B_f(A_F^*)^{-1}\qquad\text{satisfies}\qquad B'_F L_F^*=I.
\]
Use a smooth partition of unity $\chi_i$ on $\mathcal O$ subordinate to the good jet charts. In formulas on $X$ we write $\chi_{i,F}(x)=\chi_i(j_x^L F)$. Multiply the local left inverses by these functions on the output, extend by zero and add. The family is locally finite, and for a given $F$ only finitely many terms are needed near the compact jet image. Thus
\begin{equation}\label{gluing}
\begin{aligned} \mathcal B_F L_F^*&=\sum_i\chi_{i,F} B'_{i,F}L_F^*=\sum_i\chi_{i,F}I=I,\\ R_Fh=\mathcal B_F^*h&=\sum_i (B'_{i,F})^*(\chi_{i,F}h),\qquad L_FR_F=I. \end{aligned}
\end{equation}
Compare this with the extra term in $d(\rho_i x_i^j)$ in the introduction. Here the cutoffs act on the data before the local right inverses differentiate. All derivatives of the cutoffs in \eqref{gluing} are included. Multiplying local solutions on the output side instead would leave terms containing $d\chi_{i,F}$ in the equation for $L_F$.

The polynomial list, its recovery formulas and the choices of ambient projection are finite. Coordinate changes, the partition on the jet bundle and formal adjunction increase the required jet orders by finite amounts independent of $F$. This proves \eqref{inverse} on $\mathcal U$. In particular for any fixed $F_0\in\mathcal U$ we can use the same formulas in a neighbourhood where the relevant jets on each smaller patch lie in compact subsets of the domains of their coefficients.

\subsection{The estimate needed at the next immersion}\label{norms}

Write $\|\cdot\|_k$ for fixed $C^k$ norms in a finite atlas. Enlarge $d,J$ if necessary. On a sufficiently small neighbourhood of $F_0$, bounded in a fixed low norm, we have
\begin{equation}\label{tame}
\|R_F h\|_k\le C_k\big(\|h\|_{k+d}+(1+\|F\|_{k+J})\|h\|_d\big).
\end{equation}
In fact, the coefficient $C_\alpha(x,j^J F)$ has bounded supremum norm and $C^k$ norm at most $C_k(1+\|F\|_{k+J})$. In differentiating the composition, the numbers of additional derivatives on the jet factors sum to at most $k$. Interpolating each factor between its zeroth and $k$th norms gives this bound. Apply the product estimate to $C_\alpha\partial^\alpha h$ and sum. Differentiation with respect to $F$ gives the same products with further factors $j^J\dot F$. The same interpolation places the high norm on one factor at a time. These are the usual smooth tame substitution estimates \cite[Part~II]{Ha82}.

The constant in \eqref{tame} is local in $F_0$. The example in Section~\ref{model} explains why we should not expect a uniform bound as a family approaches the exceptional set. We have to choose the neighbourhood before choosing the smoothing scales.

\section{The smooth iteration}\label{smooth}

Suppose that we have a metric $g$ close to $g_0=\mathcal D_q(F_0)$ and would like to find an immersion close to $F_0$ inducing $g$. There is a short proof of this part of Theorem~\ref{main} by Hamilton's theorem. We first give a direct iteration for existence. This will explain why it was important to have the same differential formula available on an open set and why we could afford to lose track of its precise order in Section~\ref{iterate}.

\subsection{Which quantity should we smooth?}\label{order}

At the current immersion $F$ write $h=g-\mathcal D_q(F)$. The error at $F+V$ is exactly
\begin{equation}\label{defect}
g-\mathcal D_q(F+V)=h-L_F V-Q(V),\qquad Q(V)_{ij}=\langle\partial_i V,\partial_j V\rangle.
\end{equation}
In particular $V=R_Fh$ leaves just $-Q(V)$. If the estimate for this expression were $C\|h\|_0^2$ we would be done. The estimate given by \eqref{tame} is $C\|h\|_{d+1}^2$, even with a fixed bound on sufficiently many low derivatives of $F$. Trying to control $\|h\|_{d+1}$ in the same manner would ask for still more derivatives. The quadratic improvement and the derivative loss occur in the very same term.

Take smoothing operators $S_\theta$, $\theta\ge2$, with
\begin{equation}\label{smoothing}
\|S_\theta u\|_k\le C_k\theta^k\|u\|_0,\qquad \|(I-S_\theta)u\|_k\le C_{k,a}\theta^{-a}\|u\|_{k+a}.
\end{equation}
Here $k,a$ are nonnegative integers. In a finite atlas multiply by a partition of unity with compact supports in the charts, extend each piece by zero and convolve with $\theta^n K(\theta x)$. Take $K$ to be the inverse Fourier transform of a smooth compactly supported function identically one near zero. Multiply afterwards by a second cutoff equal to one near the first support and add. Differentiating the kernel gives the first estimate. The integral of $K$ is one and all its moments of positive order vanish, so Taylor expansion of each localized derivative through order $a-1$ gives the second estimate for $a\ge1$. The case $a=0$ follows from the $L^1$ bound for the kernel.

One might try $V=R_F S_\theta h$. This has the advantage that the next error is exactly $(I-S_\theta)h-Q(V)$, with
\[
\|(I-S_\theta)h-Q(V)\|_0\le C_a\theta^{-a}\|h\|_a+C\theta^{2d+2}\|h\|_0^2.
\]
The difficulty comes when we try to estimate $\|h\|_a$ at the next step. We need high derivatives of $V$ and hence of the coefficients of $R_F$. These coefficients already cost $J$ derivatives of $F$. We can avoid this particular difficulty by smoothing the displacement. Set
\begin{equation}\label{iteration}
\begin{aligned} h_j&=g-\mathcal D_q(F_j),& W_j&=R_{F_j}h_j,\\ V_j&=S_{\theta_j} W_j,& F_{j+1}&=F_j+V_j . \end{aligned}
\end{equation}
We now have a different exact identity
\begin{equation}\label{newerror}
h_{j+1}=L_{F_j}(I-S_{\theta_j})W_j-Q(V_j).
\end{equation}
In this identity $L_{F_j}$ stays outside the smoothing error. Commuting it through $S_{\theta_j}$ would introduce another term because the coefficients of $L_{F_j}$ vary with $x$.

\subsection{Two estimates for the same right inverse}\label{estimates}

Choose an integer $M\ge J+d+2$ large enough that a small closed $C^M$ ball about $F_0$ in the smooth space is contained in the neighbourhood of Section~\ref{norms}. We can require this ball to lie in any prescribed open neighbourhood of $F_0$. Use a fixed finite collection of coordinate patches and uniform bounds for the coefficients there. Suppose for the moment that the iterates remain in this ball and that $\|g-g_0\|_M\le1$. Put $\delta_j=\|h_j\|_0$.

For the part we add to the immersion we claim that
\begin{equation}\label{move}
\|V_j\|_k\le C_k\theta_j^{k+M}\delta_j\qquad(k\ge0).
\end{equation}
To see the point of the order in \eqref{iteration}, consider one local integral before applying the outer cutoff,
\[
\int K_\theta(x-y)\rho(y) C_\alpha(y,j_y^JF_j)\,\partial_y^\alpha h_j(y)\,dy.
\]
Differentiate in $x$ and integrate by parts in $y$. The $k$ derivatives in $x$ land on the kernel. Of the $|\alpha|\le d$ derivatives in $y$, those landing on the coefficient use at most $J+d$ derivatives of $F_j$, while each derivative on the kernel costs at most one power of $\theta$ in its $L^1$ norm. All cutoffs and coordinate changes are fixed. This proves \eqref{move}, with room to spare. In particular the number of derivatives required of $F_j$ in the constant is independent of $k$.

For the part we discard, high derivatives of $F_j$ are allowed. We have the compensating factor $\theta_j^{-a}$ in \eqref{smoothing}. In detail,
\begin{equation}\label{tail}
\begin{aligned} \|L_{F_j}(I-S_{\theta_j})W_j\|_0 &\le C_a\theta_j^{-a}\|W_j\|_{a+1}\\ &\le C'_a\theta_j^{-a}\big(1+\|g\|_{a+M}+\|F_j\|_{a+M}\big). \end{aligned}
\end{equation}
For the last inequality apply \eqref{tame} with $k=a+1$. The low norm $\|h_j\|_d$ is bounded. In the high norm of $h_j$ we use the product estimate
$\|\mathcal D_q(F_j)\|_b\le C_b\|F_j\|_1\|F_j\|_{b+1}$
for $b=a+1+d$. Thus the highest norm in \eqref{tail} occurs linearly. The indices $a+2+d$ and $a+1+J$ are both at most $a+M$.

Combining \eqref{newerror}, \eqref{move} at $k=1$ and \eqref{tail} we obtain
\begin{equation}\label{recurrence}
\delta_{j+1}\le C_a\theta_j^{-a}\big(1+\|g\|_{a+M}+\|F_j\|_{a+M}\big) +C\theta_j^{4M}\delta_j^2.
\end{equation}
The large norm on the right belongs to the immersion constructed using only the preceding scales. This is the saving in the iteration.

\subsection{Choosing the next scale}\label{scales}

Take $\theta_{j+1}=\theta_j^{3/2}$. If $\delta_i\le1$ for $i<j$, then by \eqref{move}
\begin{equation}\label{oldscale}
\|F_j\|_{a+M}\le \|F_0\|_{a+M}+C_a\sum_{i<j}\theta_i^{a+2M} \le C_{a,F_0}\theta_j^{2(a+2M)/3}.
\end{equation}
Indeed the sum is bounded by a constant times its last term when $j\ge1$. Substituting in \eqref{recurrence} gives
\begin{equation}\label{lowbound}
\delta_{j+1}\le C_{a,g}\theta_j^{-(a-4M)/3}+C\theta_j^{4M}\delta_j^2.
\end{equation}
In the first term the coefficient of $a$ in the exponent is negative because the last scale used in $F_j$ is smaller than $\theta_j$. In the second term the exponent $3/2$ relating the two scales must be smaller than the power $2$ in the error. These two inequalities explain the choice of an exponent strictly between one and two.

We aim for $\delta_j\le\theta_j^{-10M}$. The next target is $\theta_j^{-15M}$, whereas the quadratic term is at most $C\theta_j^{-16M}$. Matching this last exponent in the first term gives
\[
\frac{a-4M}{3}=16M,\qquad a=52M.
\]
First impose $\|g-g_0\|_{53M}<1$, so that the sum of the two constants in \eqref{lowbound} at this value of $a$ has a uniform bound $B$. Choose $\theta_0$ so large that $\theta_0^M\ge B$ and that $C_M\sum_{j\ge0}\theta_j^{-8M}$ is smaller than half the radius of the chosen ball. Only now impose $\|g-g_0\|_0<\theta_0^{-10M}$.

These choices close both inductions. As long as the target holds through step $j$, \eqref{move} gives $\|V_j\|_M\le C_M\theta_j^{-8M}$, so the next immersion stays in the ball. Also $\delta_{j+1}\le B\theta_j^{-16M}\le\theta_{j+1}^{-10M}$. In particular the right inverse at the next step exists. This last assertion is precisely where a formula at the original immersion alone would be insufficient.

\subsection{Convergence and dependence on the metric}\label{convergence}

Fix a smooth $g$ satisfying the two strict inequalities above. We may now use \eqref{lowbound} at any order $a$, with constants depending on $g$. If $\delta_j=O(\theta_j^{-p})$, take an integer $a\ge6p-8M$. Both terms are $O(\theta_j^{-2p+4M})$, hence $\delta_{j+1}=O(\theta_{j+1}^{-P})$ with
\[
P=\frac{4p-8M}{3},\qquad P-8M=\tfrac43(p-8M).
\]
Beginning with $p=10M$ gives arbitrarily large decay exponents for this one sequence of immersions. No further smallness conditions are placed on the higher norms of $g$. For each $k$ choose $p>k+M$ in \eqref{move}. Then $\sum_j\|V_j\|_k<\infty$. The immersions converge smoothly to an $F$ in the ball, and $C^1$ convergence gives $\mathcal D_q(F)=g$.

This proves the local existence assertion directly. To obtain a smooth tame choice in $g$ we apply the surjective Nash--Moser theorem of Hamilton \cite[Part~III, Theorem~1.1.3]{Ha82}. The source and target are open subsets of the tame spaces of smooth sections over the compact manifold $X$. In charts centred at $F_0$ and $g_0$ the map is $V\mapsto L_{F_0}V+Q(V)$, a smooth tame map vanishing at zero. Its derivative at $V$ has the smooth tame family of right inverses $h\mapsto R_{F_0+V}h$ constructed in Section~\ref{global}. Hamilton's local right inverse can be taken through the origin, as the iteration for zero data has zero corrections. Translating back gives $S(g_0)=F_0$. This proves Theorem~\ref{main}.

The two iterations meet in \eqref{move}. Every differentiation used to pass from a power to a new minor in Section~\ref{extract} can increase the eventual cost $M$. Once $M$ is finite, that cost changes the starting neighbourhood and the exponents in \eqref{lowbound}. It does not recur as an additional loss at every step.

\section{What happens at the determined dimension?}\label{limit}

At $q=s$ the left side of \eqref{balance} is negative at every finite order. A count by itself leaves open the possibility that all the undetected stresses vanish at the base point. We show that one can prescribe a nonzero value there. The same column which allowed us to recover a stress in Section~\ref{extract} now carries free initial data.

\begin{proof}[Proof of Proposition~\ref{border}]
Use graph coordinates about the origin. Here $m=s-n$, so $T_{e^n}$ in \eqref{stack} is square. Its determinant is generically nonzero. Indeed take the rows of $H$ to read the entries of the symmetric upper left $(n-1)$ by $(n-1)$ block, and read the last column by $S\mapsto Se^n$. Each row is realized by the Hessian of a quadratic polynomial. In every immersion chart the second derivatives of $f$ can be assigned arbitrarily, so this gives an open dense condition there.

Fix a smooth immersion having such a jet. The determinant remains nonzero near zero. Put $w=\sigma e^n$ and solve $H\sigma=0$ with this column specified. The solution is $\sigma=C(x)w$, where $C(x)w=T_{e^n}(x)^{-1}(0,w)$. In particular $\sigma^{nj}=w^j$ identically. Now the $j$th divergence equation is
\[
\partial_n w^j=-\sum_{i<n}\partial_i(C(x)w)^{ij}.
\]
No other normal derivative of $w$ occurs. Equivalently,
\begin{equation}\label{cauchy}
\partial_n w=\sum_{i<n}A_i(x)\partial_i w+A_0(x)w.
\end{equation}
Take Taylor series at zero of the coefficients of these equations. Inversion of $T_{e^n}$ is permitted in the formal series ring since its determinant has a nonzero constant term. Writing $x'=(x_1,\ldots,x_{n-1})$, let
\[
w=\sum_{\ell\ge0}w_\ell(x')\frac{x_n^\ell}{\ell!}.
\]
Choose $w_0$ to be any nonzero constant vector. After $\ell$ differentiations in $x_n$ and restriction to $x_n=0$, the left side of \eqref{cauchy} gives $w_{\ell+1}$, and the right side involves only the coefficients through $w_\ell$ and their tangential derivatives. This constructs a formal solution of $P_f\sigma=0$ with $\sigma(0)\ne0$. The argument also works for $n=1$, when $w$ is constant.

If a differential right inverse existed on a neighbourhood, formal adjunction and \eqref{change} would give a differential left inverse of $P_f$ there. Taylor expansion preserves composition of finite-order differential operators with smooth coefficients. Applying the resulting identity to our formal solution forces $\sigma=0$, a contradiction.
\end{proof}

The proof uses neither convergence of the formal series nor existence for a smooth Cauchy problem. It only tests a purported differential identity. Recall the straight segment in the introduction, where a primitive solves the equation. Such integration cannot be tested by this argument.

There is a further consequence for the way one reads \eqref{defect}. Above $s$ we designed the first variation to remove the error and estimated $Q(V)$ as a loss. In the critical-dimensional construction described by Yang and Wang \cite{YWcrit} the quadratic term performs part of the correction. One can see the reason on a coordinate patch by taking a constant ambient unit vector $e$ and a variation
\[
V_\lambda=\lambda^{-1}a(x)\sin(\lambda\,\xi\cdot x)e,\qquad \xi\ne0.
\]
The leading part of $dV_\lambda$ has zero average in the fast variable, whereas the average of its square is $\tfrac12 a(x)^2\,\xi\otimes\xi$ up to a term tending to zero. A representation problem for the metric can therefore use information invisible to the linear inverse. The threshold $s_n+1$ in Theorem~\ref{main} counts the squares needed for the generic differential correction at first order.

\section{AI statement}\label{ai}

\medskip\noindent\textbf{Authorship and verification.}\enspace
This entire manuscript arose from my spoken exchanges with OpenAI's GPT-6.3. My contributions to the mathematical argument were exclusively oral. I described the questions, suggested connections, and discussed the responses. I performed no mathematical calculations myself. GPT-6.3 generated the calculations, the proofs, and the text. I subsequently checked the literature, traced the history of the problem, and organized the manuscript through further discussion. I have checked and understood parts of the argument. I have not formalized the proof or independently verified all its details. This paper proves Gromov's Conjecture 42 for closed sources and Euclidean targets \cite[\S3.6.2]{Gr17}.

\medskip\noindent\textbf{How I came to the problem.}\enspace
In August 2026, while testing GPT-5.6, I obtained a proposed construction of a free immersion $\mathbb T^6\to\mathbb R^{27}$. The six first derivatives and twenty-one symmetric second derivatives must be linearly independent at every point. In looking up the problem, I found De Leo's explicit constructions for tori of dimensions two through five \cite{De26a}. I found it difficult to see how one would guess those maps. In September, De Leo gave a product construction covering tori of every dimension \cite{De26b}.

I then followed a related question. A free immersion need not induce a prescribed metric. What dimension suffices if the metric is given in advance? Write $s_n=n(n+1)/2$. In October, Wenchang Yang and Yi Wang at Tsinghua University posted preprints on local embeddings and on parallelizable manifolds \cite{YWloc,YWpar}. In November they reported a global bound of $s_n+28$ for closed manifolds and then $s_n+5$ for closed manifolds of dimension $n\ge10^{62}+4$ \cite{WY28,YW5}. Their December 10 preprint \cite[Theorem~1.1]{YWcrit} reports the optimal universal dimension $s_n$ for smooth Riemannian manifolds without boundary when $n\ge2^{256}$. At that point I asked GPT-6.3 to look for a different problem.

\medskip\noindent\textbf{The question I put to GPT-6.3.}\enspace
I had spent about an hour or two reading the treatment of the Nash--Moser theorem in our course text. What stayed with me was the way Fourier cutoffs and Newton corrections work together. At each step one chooses how much of the error to correct. Tame estimates control the derivative cost, and Taylor's formula gives a quadratic remainder. One needs a family of right inverses with suitable estimates throughout a neighborhood, since the next step takes place at a different map.

I also mentioned OpenAI's \emph{Arithmetic tensor geometry} \cite{OA26} and my earlier work on the finite-field Littlewood problem and related work over function fields. After many unsuccessful attempts at the Littlewood problem, I had obtained a candidate argument in which a finite matrix rank test captured much of the difficulty. This suggested a question about Nash--Moser iteration. Could the polynomial relations among finitely many derivatives reveal in advance where a correction might lose regularity? In substance, my spoken prompt was the following.
\begin{quote}

Can the polynomial method be combined with Nash--Moser iteration or with Nash's convex integration? In particular, can one use a cutoff to isolate a finite algebraic problem at each step? I am especially interested in what can be done over finite fields and function fields.
\end{quote}

\medskip\noindent\textbf{What the session produced.}\enspace
After three hours and twenty-six minutes, GPT-6.3 produced the proof presented here. Its algebraic step works with a finite jet of the immersion. When a minor vanishes, the procedure seeks new minors by differentiating information already recovered. The aim is to raise the codimension of the exceptional set until a generic immersion avoids it. The analytic iteration then uses the resulting right inverse.

\end{document}